\documentclass[12pt,a4paper]{amsart}
\usepackage[margin=23mm,top=20mm,bottom=20mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsfonts,amsmath,amssymb}
\usepackage{xcolor}
\usepackage{hyperref}
\hypersetup{colorlinks=true,
	linkcolor=blue!50!black,
	citecolor=blue!50!black,
	urlcolor=blue!50!black,
	filecolor=blue!50!black,
	pdfborder={0 0 0},
	pdftitle={The solid angle of a self-dual cone},
}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\dd}{\,d}
\newcommand{\ang}[2]{\langle #1,#2\rangle}
\newtheorem*{theorem}{Theorem}
\newtheorem*{corollary}{Corollary}
\newtheorem{lemma}{Lemma}
\begin{document}
	\title[The solid angle of a self-dual cone]{The solid angle of a self-dual cone}
	\begin{abstract}
		We prove that every self-dual cone in $\R^n$ occupies at least $2^{-n}$ of the unit sphere, with equality only for orthants, resolving the right-angle case of the spherical Blaschke--Lebesgue problem.
	\end{abstract}
	\maketitle
	
	\section{Introduction}
	
	For a closed convex cone $C\subset\R^n$, define its dual cone~$C^*$ by
	\[C^*=\{y\in\R^n:\ang{x}{y}\ge0\text{ for all }x\in C\}\]
	and let $\omega(C)=\Prob[G\in C]$ be the normalized solid angle, where~$G$ is a standard Gaussian vector in $\R^n$. An \emph{orthant} is $\R_+^n$ or any orthogonal image thereof.
	
	\begin{theorem}
		Let $C,D\subset\R^n$ be closed convex cones with $C^*\subseteq D$. Then
		\begin{equation}\label{dual}
			\omega(C)\,\omega(D)\ge 2^{-n}\omega(C\cap D).
		\end{equation}
		If $C$ and $D$ have nonempty interiors, equality holds if and only if $C=D$ is an orthant.
	\end{theorem}
	
	Taking $D=C\supseteq C^*$ in~\eqref{dual} (noting that then $C$ has nonempty interior and hence $\omega(C)>0$) readily implies the following.
	\begin{corollary}
		If a closed convex cone $C$ in $\R^n$ satisfies $C\supseteq C^*$, then 
		\[\omega(C)\ge 2^{-n}.\] 
		Equality is attained only when $C$ is an orthant.
	\end{corollary}
	
	Note that a closed cone $C$ in $\R^n$ satisfies $C=C^*$ precisely when $C\cap S^{n-1}$ is a maximal set of unit vectors with pairwise angles at most $\pi/2$, i.e., a spherical body of constant width~$\pi/2$. The corollary thus resolves the right-angle case of the spherical Blaschke--Lebesgue problem, conjectured by Bezdek \cite[Conjecture 2.17]{Bezdek}. For the relation with constant width bodies and earlier bounds see Hall, Prymak and Sujsuntinukul \cite[Section 6]{HPS}. In the opposite direction, Chen and Gao~\cite{ChenGao} proved the Gaussian correlation inequality $\omega(C\cap D)\ge\omega(C)\,\omega(D)$ whenever $C^*\subseteq D$, so~\eqref{dual} provides the sharp complementary bound $\omega(C\cap D)\le 2^n\omega(C)\,\omega(D)$.
	
	\section{Proof of the theorem}
	If $C$ or $D$ has empty interior, both sides of~\eqref{dual} vanish; assume henceforth that~$C$ and~$D$ have nonempty interiors. We prove a stronger monotonicity statement: for independent standard Gaussian vectors $G,H$ in $\R^n$, the function
	\begin{equation}\label{ratio}
		\theta\mapsto\frac{\Prob[G\in C,\ G\cos\theta+H\sin\theta\in D]}
		{((\pi-\theta)/(2\pi))^n}
	\end{equation}
	is increasing on $[0,\pi)$, strictly so unless $C=D$ is an orthant. The expression in the denominator in~\eqref{ratio} is just $\Prob[G\in C,\ G\cos\theta+H\sin\theta\in D]$ when $C=D=\R_+^n$. Comparing $\theta=0$ with $\theta=\pi/2$ yields~\eqref{dual}, together with the equality characterization.
	
	Put $c=-\cos\theta$ and, for $-1<c<1$, let
	\[
	Q_c(x,y)=\tfrac12(|x|^2+|y|^2)+c\ang{x}{y},\quad
	Z(c)=\int_{C\times D}e^{-Q_c(x,y)}\dd x\dd y .
	\]
	Write $Z_1(c)=\int_0^\infty\int_0^\infty e^{-Q_c(a,b)}\dd a\dd b$ for the one-dimensional case $C=D=\R_+$. The joint Gaussian density of $(G,G\cos\theta+H\sin\theta)$ is proportional to $\exp(-Q_c/\sin^2\theta)$. Rescaling both vectors by $\sin\theta$ leaves the cones $C,D$ unchanged and~\eqref{ratio} gets rewritten as $Z(c)/Z_1(c)^n$. By continuity at $\theta=0$ (as $\partial C$ and $\partial D$ have Gaussian measure zero), it suffices to show that $c\mapsto Z(c)/Z_1(c)^n$ is increasing on $(-1,1)$, strictly so unless $C=D$ is an orthant.
	
	Write $\E_c$ for expectation under the probability density $e^{-Q_c}/Z(c)$ on $C\times D$. Differentiating $Z(c)$ gives $-(\log Z)'(c)=\E_c\ang{x}{y}$. For $Z_1(c)$, substituting $a=tb$ ($t,b>0$) and integrating over~$b$ yields
	\begin{equation}\label{scalar}
		Z_1(c)=\int_0^\infty\frac{\dd t}{\Delta(t)},\qquad
		-Z_1'(c)=\int_0^\infty\frac{2t\dd t}{\Delta(t)^2},
		\qquad \Delta(t)=t^2+2ct+1.
	\end{equation}
	Therefore we need to show that
	\begin{equation}\label{goal}
		\int_{0}^{\infty}\frac{\E_c\ang{x}{y}\dd t}{\Delta(t)} \le \int_{0}^{\infty}\frac{2nt\dd t}{\Delta(t)^2}\,.
	\end{equation}
	To bridge the two integrands in~\eqref{goal}, we first rewrite the left-hand side. Let $\Pi_C(v)$ denote the nearest point of $C$ to $v\in\R^n$, and for $t>0$ define
	\[m_t(x,y):=x-\Pi_C(x-ty)\,.\]
	
	\begin{lemma}\label{lem:identity}
		For every $x\in C$ and $y\in\R^n$,
		\begin{equation}\label{identity}
			\int_0^\infty\frac{\ang{x}{y}\dd t}{\Delta(t)}+|\Pi_C(-y)|^2
			=\int_0^\infty\frac{2\ang{(t+c)x+(1+ct)y}{m_t(x,y)}}{\Delta(t)^2}\dd t.
		\end{equation}
	\end{lemma}
	\begin{proof}
		Let $\gamma(t)=(x-ty)/\sqrt{\Delta(t)}$, so that $\gamma'(t)=-\big((t+c)x+(1+ct)y\big)/\Delta(t)^{3/2}$. Since $C$ is a cone, we have $v-\Pi_C(v)\perp\Pi_C(v)$, and from the definition of $\Pi_C(v)$ we have
		\[
		\max_{w\in C}\bigl(\ang{v}{w}-\tfrac12|w|^2\bigr)
		=\ang{v}{\Pi_C(v)}-\tfrac12|\Pi_C(v)|^2
		=\tfrac12|\Pi_C(v)|^2.
		\]
		Since the maximizer $\Pi_C(v)$ is unique, the gradient of $\tfrac12|\Pi_C(v)|^2$ is $\Pi_C(v)$. Then, using positive homogeneity of $\Pi_C$, we get
		\[
		\frac{d}{dt}|\Pi_C(\gamma(t))|^2
		=2\ang{\gamma'(t)}{\Pi_C(\gamma(t))}
		=-\frac{2\ang{(t+c)x+(1+ct)y}{\Pi_C(x-ty)}}{\Delta(t)^2}.
		\]
		Integrating this over $t\in(0,\infty)$, using $\gamma(0)=x\in C$ and $\gamma(t)\to -y$ as $t\to\infty$, yields
		\[-\int_{0}^{\infty}\frac{2\ang{(t+c)x+(1+ct)y}{\Pi_C(x-ty)}}{\Delta(t)^2}\dd t = |\Pi_C(-y)|^2-|x|^2.\]
		Combining this with the easy calculation (using $2(t+c)/\Delta^2=-(1/\Delta)'$ and $2(1+ct)/\Delta^2=1/\Delta+(t/\Delta)'$)
		\[\int_0^\infty\frac{2\ang{(t+c)x+(1+ct)y}{x}}{\Delta(t)^2}\dd t
		=|x|^2+\int_0^\infty\frac{\ang{x}{y}\dd t}{\Delta(t)}\]
		gives~\eqref{identity}.
	\end{proof}
	
	Since $|m_t(x,y)|\le 2|x|+t|y|$ and $e^{-Q_c}$ has Gaussian decay, all integrals converge absolutely when we take expectations under~$\E_c$ in Lemma~\ref{lem:identity}:
	\begin{equation}\label{expected-id}
		\int_0^\infty\frac{\E_c\ang{x}{y}\dd t}{\Delta(t)}+\E_c|\Pi_C(-y)|^2
		=\int_0^\infty\frac{2\,\E_c\ang{(t+c)x+(1+ct)y}{m_t(x,y)}}{\Delta(t)^2}\dd t.
	\end{equation}
	Since $\E_c|\Pi_C(-y)|^2\ge 0$,~\eqref{goal} follows from the following lemma.
	
	\begin{lemma}\label{lem:section}
		For each $t>0$,
		\begin{equation}\label{section}
			\E_c\ang{(t+c)x+(1+ct)y}{m_t(x,y)}\le nt .
		\end{equation}
		Equality holds if and only if $m_t(x,y)\in C\cap D$ for every $x\in C$, $y\in D$.
	\end{lemma}
	\begin{proof}
		Fix $t>0$. Set $z=x-ty$ and write Moreau's orthogonal
		decomposition~\cite{Moreau} of~$z$ as
		\[
		z=p-q,\qquad p=\Pi_C(z)\in C,\quad q\in C^*,\quad p\perp q.
		\]
		Change variables to $(z,m)$, where $m=m_t(x,y)=x-p=ty-q$, so that
		\[
		x=p+m,\qquad y=(q+m)/t,\qquad
		dx\dd y=t^{-n}\dd z\dd m.
		\]
		Since $D$ is a cone, $(x,y)\in C\times D$ if and only if
		\[
		m\in F_z:=(C-p)\cap(D-q).
		\]
		Since $p\in C$ and $q\in C^*\subseteq D$, the closed convex set $F_z$
		contains $K:=C\cap D$, hence $0\in F_z$.
		
		Fix $z\in\R^n$. For $u\in S^{n-1}$, put
		$\rho_z(u)=\sup\{r\ge0:ru\in F_z\}$. Then
		\begin{equation}\label{infinite-rays}
			\rho_z(u)=\infty\quad\Longleftrightarrow\quad u\in K.
		\end{equation}
		Indeed, if $\rho_z(u)=\infty$, then $p+ru\in C$ and $q+ru\in D$
		for arbitrarily large~$r$. Dividing by~$r$ and passing to the limit
		gives $u\in K$. The converse follows from $K\subseteq F_z$.
		
		Put $g_z(m)=\exp\bigl(-Q_c(p+m,(q+m)/t)\bigr)$. Since
		\[
		-t\nabla_m g_z(m)=\bigl((t+c)x+(1+ct)y\bigr)g_z(m),
		\]
		integration in polar coordinates gives
		\[
		\begin{aligned}
			&\int_{F_z}\bigl(nt-\ang{(t+c)x+(1+ct)y}{m}\bigr)g_z(m)\dd m\\
			&\qquad=t\int_{F_z}\bigl(ng_z(m)+\ang{m}{\nabla_m g_z(m)}\bigr)\dd m\\
			&\qquad=t\int_{S^{n-1}}\int_0^{\rho_z(u)}
			\frac{d}{dr}\bigl(r^n g_z(ru)\bigr)\dd r\dd\sigma(u)\\
			&\qquad=t\int_{S^{n-1}\setminus K}
			\rho_z(u)^n g_z\bigl(\rho_z(u)u\bigr)\dd\sigma(u)\ge0,
		\end{aligned}
		\]
		where $\sigma$ is surface measure and the last equality follows
		from~\eqref{infinite-rays} and the Gaussian decay of~$g_z$.
		Integrating over $z\in\R^n$ proves~\eqref{section}.
		
		Since $g_z>0$, the last integral vanishes precisely when
		$\rho_z(u)=0$ for almost every $u\in S^{n-1}\setminus K$, or
		equivalently, when $\operatorname{vol}(F_z\setminus K)=0$.
		Thus equality holds in~\eqref{section} if and only if
		$\operatorname{vol}(F_z\setminus K)=0$ for almost every~$z$.
		Changing variables back, this means that $m_t(x,y)\in K$ for
		almost every $(x,y)\in C\times D$. Since $m_t$ is continuous,
		$K$ is closed and $C\times D$ is the closure of its interior,
		this is equivalent to $m_t(x,y)\in K$ for every $(x,y)\in C\times D$.
	\end{proof}
	
	Combining~\eqref{expected-id} and~\eqref{section} yields~\eqref{goal}, so $Z/Z_1^n$ is increasing on $(-1,1)$.
	
	\medskip
	It remains to show that $Z/Z_1^n$ is strictly increasing unless $C=D$ is an orthant. If $(\log Z)'(c)=n(\log Z_1)'(c)$ for some $c\in(-1,1)$, then~\eqref{expected-id} and~\eqref{section} force $\E_c|\Pi_C(-y)|^2=0$, so $\Pi_C(-y)=0$ on~$D$ by continuity; hence $D\subseteq C^*$. Combined with $C^*\subseteq D$ this gives $D=C^*$. Equality also holds in~\eqref{section} for almost every $t>0$. Fix any $t>0$ where equality holds, and take $x$ on an extreme ray of~$C$ and $y$ on an extreme ray of~$C^*$. Writing $z=x-ty=p-q$ with $p=\Pi_C(z)\in C$, $q=p-z\in C^*$, and $p\perp q$, Lemma~\ref{lem:section} gives $m_t:=m_t(x,y)\in C\cap C^*$ and
	\[
	x=p+m_t,\qquad ty=q+m_t,\qquad m_t\in C\cap C^*.
	\]
	Unless the rays $\R_+ x$ and $\R_+ y$ coincide, extremality forces $m_t=0$, so $x=p\perp q=ty$.
	
	Because both $C$ and $C^*$ have nonempty interiors, both cones are full dimensional and pointed, so each has a compact base and is generated by its extreme rays. In particular, the extreme rays of~$C^*$ span~$\R^n$, so no extreme ray $\R_+ x$ of~$C$ can be orthogonal to every extreme ray of~$C^*$; some extreme ray of~$C^*$ must therefore coincide with $\R_+ x$. By symmetry, $C$ and $C^*$ have the same set~$\mathcal{E}$ of extreme rays. Any two distinct rays in~$\mathcal{E}$, viewed as an extreme ray of~$C$ and an extreme ray of~$C^*$, are therefore orthogonal. Since the rays in~$\mathcal{E}$ span~$\R^n$ and generate~$C$, the cone $C=D$ is an orthant. Conversely, when $C=D$ is an orthant, the ratio~\eqref{ratio} is identically~$1$.\hfill$\square$
	
	\subsection*{AI-use disclosure}
	Large language models were used to assist in discovering, simplifying, and editing the proof and manuscript. All mathematical arguments were verified by the contributor.

\end{document}